\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,top=1.02in,bottom=1.02in,headheight=23pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.93]{helvet}
\usepackage{microtype,graphicx,tikz,booktabs,enumitem,xcolor,titlesec,fancyhdr,caption}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{143A4C}
\definecolor{wave}{HTML}{066662}
\definecolor{rust}{HTML}{A34128}
\definecolor{dim}{HTML}{4D616B}
\usepackage[colorlinks=true,linkcolor=wave,citecolor=wave,urlcolor=wave,bookmarksnumbered=true]{hyperref}
\setlist{itemsep=2pt,topsep=3pt,leftmargin=2.2em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{rust}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{5pt}
\newtheoremstyle{tidy}{7pt}{7pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{tidy}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathcal A}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lead}[1]{\par\noindent{\bfseries\color{ink}#1.}\enspace}
\DeclareCaptionLabelSeparator{gap}{.\enspace}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{wave}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrulewidth}{0pt}\fancyfoot[R]{\small\color{dim}\thepage}}
\newcommand{\front}[2]{%
\thispagestyle{first}
\noindent{\sffamily\footnotesize\bfseries\color{wave}LEARNED RESPONSE LABS}\par
\vspace{6pt}\noindent{\color{ink}\fontsize{23.2}{28}\selectfont\bfseries #1\par}
\vspace{3pt}\noindent{\color{ink}\large #2\par}
\vspace{6pt}\noindent{\large Adam Guetz}\footnote{ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}. See ``A note on process'' for authorship and review status.}\hfill{\small\sffamily\color{dim}December 30, 2026}\par
\vspace{3pt}\noindent{\color{wave}\rule{\linewidth}{.65pt}}\par\vspace{4pt}}
\newcommand{\shorttitle}{Which pieces of the amplituhedron fit together?}
\hypersetup{pdftitle={Which pieces of the amplituhedron fit together?},pdfauthor={Adam Guetz}}

\pdftrailerid{}
\begin{document}
\front{Which pieces of the amplituhedron\\fit together?}{It can depend on the matrix,\\and all subdivisions together can form an unexpected sphere}

\noindent The amplituhedron is a region in a space of $k$-planes. It is the image of a space that is cut into finitely many cells, and the map depends on a positive matrix $Z$. If the images of some of these cells fill the region without overlap, they form a \emph{subdivision}. If moreover no cell covers a point twice, they form a \emph{tiling}. For $m=4$ tilings give formulas for scattering amplitudes. We answer two questions of Galashin and Lam \cite{GL} about the ways in which cells fit together.

\textbf{Does it depend on the matrix whether two images overlap?} Galashin and Lam conjectured for even $m$ that it does not. \textbf{It does, for all $k,m\ge2$ and $n\ge k+m+3$.} There are two tiles whose images are disjoint for some positive matrices and overlap for others. A hexagon decides between the two cases: two of its long diagonals cross on one side of the third one or on the other. The smallest case, $k=m=2$ and $n=7$, was found by Parisi, Sherman-Bennett and Williams \cite{PSW}.

\textbf{What do all subdivisions look like together?} Ordered by refinement they form a partially ordered set, and this set has a shape. If $k=1$, the amplituhedron is a cyclic polytope, and the shape is a sphere up to homotopy \cite{RS}. Galashin and Lam asked whether it is always homotopy equivalent to a sphere of dimension $k(n-k-m)-1$. \textbf{For $k=2$, $m=4$ and $n=8$ it is a sphere of dimension two and not three.} Two large pieces, which can be contracted to points, are joined by a thin ring. One dimension is missing because of the two \emph{four-mass cells}. The map folds them, and so they cover some points twice. We show that they occur in no subdivision, and neither do twelve larger cells around them.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.12]
\foreach \xs/\pa/\pb/\ca/\cb/\cc/\cd/\lab in {0/238/102/-.8127/-.2958/-.6626/.5562/{$\Delta>0$: the images overlap},6.4/282/58/.8127/.2958/.6626/-.5562/{$\Delta<0$: the images are disjoint}}{
\begin{scope}[shift={(\xs,0)}]
\coordinate (0) at (200:2); \coordinate (1) at (\pa:2); \coordinate (2) at (320:2);
\coordinate (3) at (20:2); \coordinate (4) at (\pb:2); \coordinate (5) at (140:2);
\fill[wave,opacity=.17] (0)--(3)--(4)--cycle;
\fill[ink,opacity=.15] (1)--(2)--(5)--cycle;
\draw[dim,line width=.6pt] (0)--(1)--(2)--(3)--(4)--(5)--cycle;
\fill[rust,opacity=.85] (0,0)--(\ca,\cb)--(\cc,\cd)--cycle;
\draw[ink,line width=.8pt] (0)--(3) (1)--(4) (2)--(5);
\node[ink] at (200:2.27) {\small$0$}; \node[ink] at (\pa:2.27) {\small$1$}; \node[ink] at (320:2.27) {\small$2$};
\node[ink] at (20:2.27) {\small$3$}; \node[ink] at (\pb:2.27) {\small$4$}; \node[ink] at (140:2.27) {\small$5$};
\node[ink] at (0,-2.75) {\small\lab};
\end{scope}}
\end{tikzpicture}
\caption{The hexagon that decides in Theorem~\ref{thm:pair}. Its corners are given by the minors of $Z$, see Section~\ref{sec:hexagon}. The two tiles use the labels $0,3,4$ and $1,2,5$, which form the two shaded triangles, and all further labels $6,7,\dots$ together. The long diagonals bound the red triangle. Left: the diagonals $03$ and $25$ cross on the same side of the diagonal $14$ as the corners $2$ and $3$. Then the red triangle lies in both shaded triangles, and the images of the two tiles overlap. Right: they cross on the other side, and the images are disjoint.}\label{fig:hexagon}
\end{figure}

\section{Two questions}\label{sec:question}

\lead{The region} Let $k,m\ge1$ and $n\ge k+m$. A real $n\times(k+m)$ matrix $Z$ is \emph{positive} if all its maximal minors are positive. Its rows are $Z_0,\dots,Z_{n-1}$, and we call $0,\dots,n-1$ the \emph{labels}. A real $k\times n$ matrix is \emph{nonnegative} if it has rank $k$ and none of its maximal minors is negative. We call its row space a \emph{nonnegative plane}, and we often write a matrix for its row space. The \emph{amplituhedron} $\A_{n,k,m}(Z)$ consists of the row spaces of all products $CZ$ with a nonnegative $C$ \cite{AT}. These are $k$-planes in $\R^{k+m}$. The amplituhedron is compact, and its dimension is $km$.

\lead{The cells} Two nonnegative planes are in the same \emph{cell} if the same maximal minors are nonzero. There are finitely many cells, and the closure of a cell is a union of cells \cite{Pos}. We write $S\le T$ if the cell $S$ lies in the closure of the cell $T$. The \emph{image} of a cell $S$ consists of the planes $CZ$ with $C\in S$. Its \emph{closed image} is the image of the closure of $S$, and this is the closure of the image. A \emph{lift} of a plane $Y$ is a nonnegative plane $C$ with $CZ=Y$. A cell of dimension $km$ is a \emph{tile} if different planes in it have different images. Then its image is open.

\lead{Subdivisions} Let $P$ be a cell whose image has dimension $km$. A \emph{subdivision} of the closed image of $P$ is a collection of cells $S\le P$ whose images have dimension $km$, are pairwise disjoint, and have a dense union in the closed image of $P$ \cite[Definition~7.1]{GL}. It is \emph{proper} if it is not $\{P\}$. It is a \emph{tiling} if all its cells are tiles. If all minors are positive on $P$, then the closed image is the amplituhedron, and we speak of its subdivisions and its tilings.

\lead{The first question} Galashin and Lam conjectured for even $m$ that it does not depend on the positive matrix $Z$ whether the images of two given cells are disjoint \cite[Conjecture~3.8(2)]{GL}. They write that this is widely believed in the physics literature.

\begin{theorem}\label{thm:pair}
Let $k,m\ge2$, $n=k+m+3$ and $T=\{6,\dots,n-1\}$. Let $S$ be the cell on which exactly the minors with all labels in $\{0,3,4\}\cup T$ are positive, and let $S'$ be the cell on which exactly those with all labels in $\{1,2,5\}\cup T$ are positive. For every positive $Z$ both cells are tiles. Write $[abc]$ for the maximal minor of $Z$ without the rows $a,b,c$, and put
\begin{equation}\label{eq:delta}
\Delta(Z)=[025]\,[134]-[014]\,[235].
\end{equation}
The images of $S$ and $S'$ have a common point if and only if $\Delta(Z)>0$. There are positive matrices with $\Delta(Z)>0$, and there are positive matrices with $\Delta(Z)<0$.
\end{theorem}

If there is a common point, then the images overlap in a nonempty open set. For larger $n$ we can use the theorem for any $k+m+3$ rows of $Z$, with zero columns at the other labels. So the conjecture fails for all $k\ge2$, even $m\ge2$ and $n\ge k+m+3$. For example, let the rows of $Z$ be $(1,x,\dots,x^{k+m-1})$ for $x=0,1,2,3,\theta,5,6,\dots,n-1$ with $3<\theta<5$. Then the images of $S$ and $S'$ overlap if and only if $\theta>\frac{10}3$. For $m=4$ both cells are BCFW cells \cite[Definition~7.1 and Example~7.5]{ELP}. So not even two BCFW tiles have to keep their relation when $Z$ changes.

For $k=2$ the number of labels in the theorem is the smallest possible.

\begin{proposition}\label{prop:few}
Let $k=2$. If two cells have nonzero columns at no more than $m+4$ labels together, then it does not depend on the positive matrix $Z$ whether their images are disjoint.
\end{proposition}

\lead{The second question} A subdivision \emph{refines} another one if each of its cells lies in the closure of a cell of the other one. In this order the proper subdivisions of the amplituhedron form a finite partially ordered set. Such a set has a \emph{space}, its order complex, with one simplex for every chain $x_0<x_1<\dots<x_r$. For a convex polygon and its subdivisions by diagonals the space is a sphere. For $k=1$ the amplituhedron is a cyclic polytope with $n$ corners, and Rambau and Santos showed that the space of its proper subdivisions is homotopy equivalent to a sphere of dimension $n-m-2$ \cite{RS}. Galashin and Lam asked whether for all $k$ and even $m$ the space is homotopy equivalent to a sphere of dimension $k(n-k-m)-1$ \cite[Problem~13.13]{GL}. This is so for $n=k+m+1$, and for $k=m=2$, $n=6$ they found the homology of a sphere of dimension three. (They only admit collections that are subdivisions for all positive $Z$. In the case below this makes no difference.)

They also point to a possible obstruction, the \emph{four-mass cell} for $k=2$, $m=4$ and $n=8$. Its dimension is $km$, but it is not a tile. The equations for a lift have two complex solutions in general \cite[Section~11]{ABC}, \cite[Example~13.12]{GL}, and for some planes both of them lie in the cell. To describe it we need a notation.

\lead{Cells for $k=2$} The columns of a nonnegative $2\times n$ matrix are vectors in the plane. The nonzero ones turn counterclockwise, by at most half a turn altogether. A cell is given by the labels of the nonzero columns and by the \emph{blocks} of labels with parallel columns. We write strokes between the blocks and leave out the zero columns. For example $01|2|34|5|67$ has five blocks. A block can contain the last and the first label, as in $12|34|56|70$. We call a block with two labels a \emph{pair}. A cell with $w$ nonzero columns and $b$ blocks has dimension $w+b-4$. We have $S\le T$ if and only if all minors that are positive on $S$ are positive on $T$, since one can turn parallel columns apart a little and add short columns.

\begin{theorem}\label{thm:fold}
Let $k=2$, $m=4$, $n=8$, and let $Z$ be positive. Let $P$ be a cell without zero columns whose blocks have one or two labels. If $\{i,i+1\}$ and $\{i+4,i+5\}$ are blocks of $P$ for some $i$, where we count modulo $8$, then $P$ belongs to no subdivision of the amplituhedron. There are $14$ such cells. Moreover, the closed image of $0|1|23|45|67$ has no proper subdivision.
\end{theorem}

We call the pairs $\{i,i+1\}$ and $\{i+4,i+5\}$ \emph{opposite}. The four-mass cells $01|23|45|67$ and $12|34|56|70$ are two of the $14$ cells. In the other twelve one pair, or two opposite pairs, are split into single labels. The last cell in the theorem is, up to a rotation of the labels, the cell in \cite[Example~13.12]{GL}. Galashin and Lam asked whether it has a proper subdivision and whether it belongs to a subdivision of the amplituhedron. The answer to both questions is no.

\begin{theorem}\label{thm:list}
Let $k=2$, $m=4$ and $n=8$. The amplituhedron has $3262$ tilings, each with $20$ tiles, and $39634$ proper subdivisions. The lists are the same for all positive matrices $Z$. Every subdivision can be refined to a tiling, and any two tilings are connected by flips.
\end{theorem}

A flip exchanges some tiles of a tiling for others that fill the same cell of dimension $9$. We come back to this at the end of Section~\ref{sec:list}.

\begin{theorem}\label{thm:sphere}
Let $k=2$, $m=4$, $n=8$, and let $Z$ be positive. The space of the proper subdivisions of the amplituhedron is homotopy equivalent to a sphere of dimension two.
\end{theorem}

Here $k(n-k-m)-1=3$. So the answer to the second question is no.

\lead{What was known} For $k=m=2$ and $n=7$ Parisi, Sherman-Bennett and Williams found that the two tiles of Theorem~\ref{thm:pair} have disjoint images for some positive matrices, but not for all \cite[Section~11.3]{PSW}. They also report many such changes for $n=8$. The criterion, the other values of $k$ and $m$, and Proposition~\ref{prop:few} seem to be new. For even $m$ and $n=k+m+1$ the subdivisions were studied by Mohammadi, Monin and Parisi \cite{MMP}. For Theorems~\ref{thm:fold} to~\ref{thm:sphere} we have found no earlier source. We use the BCFW tiling of Even-Zohar, Lakrec and Tessler \cite{ELT} as a starting point. Where the four-mass cell folds is described in \cite{Gue}.

\section{Two matrices with the same image}\label{sec:two}

A common point of two images is given by two nonnegative matrices $C$ and $D$ for which $CZ$ and $DZ$ have the same row space. After a change of basis we have $CZ=DZ$. By the following lemma $D$ is still nonnegative.

\begin{lemma}\label{lem:orient}
Let $Z$ be positive and let $C$ be nonnegative. Then $CZ$ has rank $k$. If $CZ=DZ$ for a matrix $D$ of rank $k$ whose nonzero maximal minors all have the same sign, then this sign is positive.
\end{lemma}

\begin{proof}
There is a $(k+m)\times k$ matrix $B$ for which all maximal minors of $ZB$ are positive. To see this, let $r=k+m$ and $x=\sum_i(-\eta)^iZ_i$ with a small $\eta>0$. Let $i_1<\dots<i_{r-1}$ be labels, and let $q$ be the smallest label that is not among them. In $\det(x,Z_{i_1},\dots,Z_{i_{r-1}})$ the terms with $i<q$ vanish, and the term with $i=q$ is $(-\eta)^q\det(Z_q,Z_0,\dots,Z_{q-1},\dots)=\eta^q\det(Z_0,\dots,Z_q,\dots)$. So the determinant is positive if $\eta$ is small. Hence the rows $Z_i$ have positive maximal minors in the quotient by $x$, too, and this quotient has dimension $r-1$. After $m$ steps we arrive at dimension $k$.

Now $\det(CZB)=\sum_Ip_I(C)\,p_I(ZB)>0$, where $p_I$ is the minor with the columns, respectively rows, in $I$. So $CZ$ has rank $k$. The same sum for $D$ has the sign of the minors of $D$.
\end{proof}

\lead{The relations} Let $\ell=n-k-m\ge1$. There are vectors $g_0,\dots,g_{n-1}\in\R^\ell$ with $\sum_i(-1)^ig_i\otimes Z_i=0$ such that for $i_1<\dots<i_\ell$ the determinant $\det(g_{i_1},\dots,g_{i_\ell})$ is the maximal minor of $Z$ without the rows $i_1,\dots,i_\ell$. In particular it is positive. This is the usual rule for complementary minors. Every linear relation between the rows of $Z$ has the form $\sum_i(-1)^i\lambda(g_i)Z_i=0$ with a linear function $\lambda$. So for two matrices with the columns $C_i$ and $D_i$ we have $CZ=DZ$ if and only if there is a $k\times\ell$ matrix $A$ with
\begin{equation}\label{eq:diff}
C_i-D_i=(-1)^iAg_i\qquad\text{for all }i.
\end{equation}

\lead{Where nothing can change} For $n\le k+m+1$ any two positive matrices differ only by a change of basis of $\R^{k+m}$ and by positive factors of the rows, and the cells do not notice such factors. So nothing depends on $Z$. For $k=1$ the matrix $A$ in \eqref{eq:diff} is a linear function, and the signs of the determinants $\det(g_{i_1},\dots,g_{i_\ell})$ determine which signs the numbers $Ag_i$ can have together. So for $k=1$ it does not depend on $Z$ either whether two images are disjoint.

\lead{The angle rule} Let $k=2$, and let $c$, $d$ and $e\ne0$ be vectors in the plane with $c-d=e$. We measure angles from the direction of $e$, between $-\pi$ and $\pi$. If $c$ and $d$ are not zero, then their angles $\gamma$ and $\delta$ satisfy
\begin{equation}\label{eq:angle}
0<\gamma<\delta<\pi\quad\text{or}\quad-\pi<\delta<\gamma<0\quad\text{or}\quad(\gamma,\delta)\in\{(0,0),(0,\pi),(\pi,\pi)\}.
\end{equation}
If $d=0$, then $\gamma=0$, and if $c=0$, then $\delta=\pi$. Conversely, if the directions of $c$ and $d$ satisfy these conditions, then we can choose their lengths so that $c-d=e$. So for each label \eqref{eq:diff} is a condition on the three directions of $C_i$, $D_i$ and $(-1)^iAg_i$ only.

\begin{proof}[Proof of Proposition~\ref{prop:few}]
We leave out the labels at which both cells have zero columns. Let $N\le m+4$ labels remain. If $N\le m+2$, then the rows of $Z$ are independent, and $CZ=DZ$ implies $C=D$. So the images are disjoint for every $Z$ if the cells are different. Let $N=m+2+\ell$ with $\ell=1$ or $2$. Suppose that $C$ and $D$ lie in the two cells and satisfy \eqref{eq:diff}, and let $Z'$ be another positive matrix, with vectors $g_i'$.

Suppose first that $\ell=2$ and that $A$ is invertible. The vectors $g_i$ turn strictly in one direction, by less than half a turn altogether. The same holds for the vectors $Ag_i$, and for the vectors $A'g'_i$, where $A'$ is the identity or a reflection. We choose $A'$ such that the direction of turning is the same. Then there is a homeomorphism of the circle of directions that preserves the orientation, commutes with $x\mapsto-x$, and takes the direction of $Ag_i$ to that of $A'g'_i$ for all $i$. We apply it to the directions of all columns of $C$ and $D$. The conditions of the angle rule and the signs of the minors depend only on the cyclic order of the directions and their opposites. So there are lengths for which the new matrices $C'$ and $D'$ lie in the same cells as $C$ and $D$ and satisfy \eqref{eq:diff} for $Z'$. The two images for $Z'$ have a common point.

Suppose that $A$ has rank one. Then $Ag_i=\lambda(g_i)\,a$ with a vector $a\ne0$ and a linear function $\lambda\ne0$. For $\ell=1$ all numbers $\lambda(g_i)$ have the same sign. For $\ell=2$ they change their sign at most once, and at most one of them is zero. The same patterns of signs occur for the $g'_i$. So there is a linear function $\lambda'$ for which $\lambda'(g'_i)$ always has the sign of $\lambda(g_i)$. We keep the directions of all columns and change only the lengths. Finally, if $A=0$, then $C=D$ and the two cells are equal.
\end{proof}

\section{Two tiles and a hexagon}\label{sec:hexagon}

We prove Theorem~\ref{thm:pair}. Here $\ell=3$, and the vectors $g_0,\dots,g_{n-1}\in\R^3$ satisfy $\det(g_a,g_b,g_c)=[abc]>0$ for $a<b<c$. For labels $a\ne b$ let
\[
f_{ab}(x)=\det(x,g_a,g_b).
\]
This linear function vanishes on the plane through $g_a$ and $g_b$. The sum of the functions $f_{01},f_{12},\dots,f_{n-1,0}$ is positive at all $g_i$. So we can multiply the $g_i$ by positive numbers such that they lie in an affine plane, and there they are the corners of a convex polygon, in this order. Figure~\ref{fig:hexagon} shows the first six corners. In pictures we do not distinguish a vector from its positive multiples.

\lead{Both cells are tiles} Let $I=\{0,3,4\}\cup T$ and $J=\{1,2,5\}\cup T$. Each has $k+m$ elements, so the rows $Z_i$ with $i\in I$ are a basis of $\R^{k+m}$. Hence a plane in $S$ is determined by its image, and $\dim S=km$. The same holds for $S'$ and $J$.

\lead{Vectors in the quotient} Let $Y$ be a $k$-plane in $\R^{k+m}$, and let $\bar Z_i$ be the image of $Z_i$ in the quotient $\R^{k+m}/Y$, which has dimension $m$. Put
\[
a_i=(-1)^i\bar Z_i\ \text{ for }i=0,3,4\qquad\text{and}\qquad b_j=-(-1)^j\bar Z_j\ \text{ for }j\in J.
\]
Then $\sum_i(-1)^ig_i\otimes Z_i=0$ becomes
\begin{equation}\label{eq:ab}
\sum_{i=0,3,4}g_i\otimes a_i=\sum_{j\in J}g_j\otimes b_j.
\end{equation}

\begin{lemma}\label{lem:lists}
The plane $Y$ lies in both images if and only if for one of the two orientations of the quotient all $m\times m$ minors of the two lists
\begin{equation}\label{eq:lists}
a_0,a_3,a_4,b_6,\dots,b_{n-1}\qquad\text{and}\qquad b_1,b_2,b_5,b_6,\dots,b_{n-1}
\end{equation}
are positive. All vectors in $\R^m$ that satisfy \eqref{eq:ab} and span $\R^m$ come from a plane $Y$ in this way.
\end{lemma}

\begin{proof}
Let $M$ be a $k\times(k+m)$ matrix with row space $Y$. We orient the quotient by $\det(M,\cdot)$. There is exactly one matrix $C$ with $CZ=M$ whose columns outside $I$ are zero. For $i_1<\dots<i_m$ in $I$ let $B$ be the set of the other $k$ labels in $I$. If we expand the rows of $M=CZ$, only the minor $p_B(C)$ occurs, and we get
\[
\det(M,Z_{i_1},\dots,Z_{i_m})=(-1)^{c+\pi(i_1)+\dots+\pi(i_m)}\;p_B(C)\;\det(Z_i)_{i\in I},
\]
where $\pi(i)=0,1,2,\dots$ is the position of $i$ in $I$, and $c$ depends only on $k$ and $m$. The signs $(-1)^{\pi(i)}$ are the signs in the definition of $a_0,a_3,a_4,b_6,\dots$ So the minors of $C$ with labels in $I$ all have the same sign if and only if this holds for the minors of the first list. The same is true for $J$ and the second list, with the same $c$. If $Y$ lies in both images, then the signs for the two matrices are equal by Lemma~\ref{lem:orient}, and so the signs for the two lists are equal, too. The converse is clear.

For the last claim, vectors $\bar Z_i\in\R^m$ with $\sum_i(-1)^ig_i\otimes\bar Z_i=0$ satisfy all relations between the rows of $Z$. So there is a linear map with $Z_i\mapsto\bar Z_i$. If the $\bar Z_i$ span $\R^m$, its kernel has dimension $k$, and this is $Y$.
\end{proof}

\lead{The red triangle} The points where the long diagonals of the hexagon meet are
\[
c_1=[025]\,g_3+[235]\,g_0,\qquad c_2=[014]\,g_3+[134]\,g_0,\qquad c_3=[125]\,g_4+[245]\,g_1.
\]
In terms of cross products they are $c_1=(g_0\times g_3)\times(g_2\times g_5)$, $c_2=(g_0\times g_3)\times(g_1\times g_4)$ and $c_3=(g_1\times g_4)\times(g_2\times g_5)$. We have $f_{ab}(x)=x\cdot(g_a\times g_b)$. So the values of $f_{03}$, $f_{25}$ and $f_{14}$ are
\begin{equation}\label{eq:values}
(0,0,-\Delta)\text{ at }c_1,\qquad(0,\Delta,0)\text{ at }c_2,\qquad(\Delta,0,0)\text{ at }c_3,
\end{equation}
where $\Delta=\det(g_0\times g_3,\,g_1\times g_4,\,g_2\times g_5)$. If we compute $f_{25}(c_2)$ from the first formula for $c_2$, we see that this is the number in \eqref{eq:delta}. It vanishes if the three diagonals pass through one point. And it is positive if and only if $c_1$ lies on the same side of the diagonal $14$ as $g_2$ and $g_3$, because $f_{14}(g_2)=-[124]$ and $f_{14}(g_3)=-[134]$ are negative.

\begin{lemma}\label{lem:triangle}
\begin{enumerate}
\item If $f_{03}(Q)>0$, $f_{25}(Q)>0$, $f_{05}(Q)<0$ and $f_{14}(Q)<0$ for some $Q\in\R^3$, then $\Delta>0$.
\item If $\Delta>0$ and $Q$ is a positive combination of $c_1,c_2,c_3$, then $f_{14}(Q)<0$, and $Q$ is a positive combination of $g_0,g_3,g_4$ and also a positive combination of $g_1,g_2,g_5$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We have
\[
f_{14}=\frac{[145]}{[035]}\,f_{03}+\frac{[014]}{[025]}\,f_{25}+\frac{\Delta}{[025]\,[035]}\,f_{05}.
\]
Indeed both sides have the values $[145]$ at $g_5$, $[014]$ at $g_0$ and $-[134]$ at $g_3$, and these three vectors are a basis. So under the assumptions $\Delta f_{05}(Q)<0$, and hence $\Delta>0$.

(ii) By \eqref{eq:values} we have $f_{14}(Q)<0$, $f_{03}(Q)>0$ and $f_{25}(Q)>0$. The points $c_1$ and $c_2$ are positive combinations of $g_0$ and $g_3$, and $c_3$ is one of $g_1$ and $g_4$. So $f_{34}$, $f_{40}$ and $f_{12}$ are positive at all three points, since they are nonnegative at $g_0,g_1,g_3,g_4$ and vanish neither at both $g_0$ and $g_3$ nor at both $g_1$ and $g_4$. Finally
\[
f_{51}(c_1)=[025][135]-[235][015]=[125][035],\qquad f_{51}(c_2)=[014][135]-[134][015]=[013][145]
\]
by the Pl\"ucker relations, and $f_{51}(c_3)=[125][145]$. The first claim about combinations follows from $f_{03},f_{34},f_{40}>0$, the second one from $f_{12},f_{25},f_{51}>0$.
\end{proof}

\lead{A common point needs $\Delta>0$: the case $m=2$} Suppose that all $2\times2$ minors of the lists \eqref{eq:lists} are positive. Let $t=n-1$ be the last label. All vectors except $b_t$ lie in the open half-plane of the vectors $x$ with $\det(x,b_t)>0$. If we tilt it a little, it also contains $b_t$. So we can choose coordinates in which each vector is a positive multiple of $(W,1)$ for some number $W$. Let $\alpha_i(W_i,1)$ be the vector with the label $i$. Since $\det((W,1),(W',1))=W-W'$, the lists say that
\begin{equation}\label{eq:chains}
W_0>W_3>W_4>W_6>\dots>W_t\qquad\text{and}\qquad W_1>W_2>W_5>W_6>\dots>W_t.
\end{equation}
For every number $w$ we apply the linear function $(x,y)\mapsto x-wy$ to \eqref{eq:ab} and get
\begin{equation}\label{eq:cut}
\sum_{i=0,3,4}\alpha_i(W_i-w)\,g_i=\sum_{j\in J}\alpha_j(W_j-w)\,g_j.
\end{equation}
This is a linear relation between the corners of a convex polygon. If it is not trivial, then the labels with positive coefficients (after we have brought all terms to one side) cannot be separated from those with negative coefficients by a line. So the coefficients change their sign at least three times as the label runs from $0$ to $t$, where zeros are left out.

Let $w$ grow from $W_6$ to infinity. At first the signs at the labels $0,\dots,5$ and at $T$ are $+--++-$ and $+$. The sign at $i\in\{0,3,4\}$ changes from $+$ to $-$ when $w$ passes $W_i$, and the sign at $j\in\{1,2,5\}$ changes from $-$ to $+$. By \eqref{eq:chains} the labels $4,3,0$ are passed in this order, and so are $5,2,1$. The table shows that there is only one possibility.
\par\nobreak\vskip1ex{\centering\small
\begin{tabular}{@{}lcccc@{}}
\toprule
passed so far&signs at $0,\dots,5$ and $T$&next&the other one instead&both at once\\
\midrule
none&$+--++-\;+$&$4$&$5$: $\;+--+++\;+$&$+--+00\;+$\\
$4$&$+--+--\;+$&$5$&$3$: $\;+-----\;+$&$+--0-0\;+$\\
$4,5$&$+--+-+\;+$&$2$&$3$: $\;+----+\;+$&$+-00-+\;+$\\
$4,5,2$&$+-++-+\;+$&$3$&$1$: $\;++++-+\;+$&$+0+0-+\;+$\\
$4,5,2,3$&$+-+--+\;+$&$0$&$1$: $\;+++--+\;+$&$00+--+\;+$\\
\bottomrule
\end{tabular}\par}\vskip1.2ex
\noindent In the last two columns there are only two changes of sign. So
\begin{equation}\label{eq:order}
W_t<\dots<W_6<W_4<W_5<W_2<W_3<W_0<W_1.
\end{equation}

Now let $Q$ be the vector in \eqref{eq:cut} for $w=W_t$. By \eqref{eq:order} it is a positive combination of $g_0,g_3,g_4$, and it is also a positive combination of the $g_j$ with $j\in J$, $j\ne t$. From the first expression we get $f_{03}(Q)>0$ and $f_{05}(Q)<0$, and from the second one $f_{25}(Q)>0$. For $f_{14}(Q)$ consider
\[
\varphi(w)=\sum_{i=0,3,4}\alpha_i(W_i-w)\,f_{14}(g_i)=\sum_{j\in J}\alpha_j(W_j-w)\,f_{14}(g_j).
\]
Here $f_{14}$ vanishes at $g_1$ and $g_4$, is negative at $g_2$ and $g_3$, and is positive at $g_0,g_5,g_6,\dots$ So the first sum gives $\varphi(W_3)=\alpha_0(W_0-W_3)[014]>0$. In the second sum for $w=W_2$ only the terms with $j=5$ and $j\in T$ are left, and so $\varphi(W_2)<0$. Since $W_2<W_3$, the affine function $\varphi$ increases. Hence $f_{14}(Q)=\varphi(W_t)<0$, because $W_t<W_2$. By Lemma~\ref{lem:triangle}(i) we have $\Delta>0$.

\lead{A common point needs $\Delta>0$: larger $m$} Let $m\ge3$, and suppose that all $m\times m$ minors of the lists \eqref{eq:lists} are positive. In the quotient of $\R^m$ by the last vector $b_{n-1}$ all $(m-1)\times(m-1)$ minors of the shorter lists without $b_{n-1}$ are positive, for a suitable orientation. And \eqref{eq:ab} holds there with the vectors $g_0,\dots,g_{n-2}$ only. These vectors belong to a positive matrix with $n-1$ rows and $k+m-1$ columns, and $\Delta$ is the same number, because it depends only on $g_0,\dots,g_5$. So we have a common point for $m-1$ and the same $k$ and $\Delta$. After $m-2$ steps we are in the case $m=2$, and thus $\Delta>0$. Here the set $T$ still has $k-1\ge1$ elements.

\lead{Overlap for $\Delta>0$: the case $k=2$} Now let $k=2$, so $n=m+5$, and let $\Delta>0$. Let $Q$ be as in Lemma~\ref{lem:triangle}(ii). There is a $2\times3$ matrix $A$ with $\det(Ax,Ay)=-\det(Q,x,y)$ for all $x,y\in\R^3$. Put $h_i=Ag_i$, so that $\det(h_a,h_b)=-f_{ab}(Q)$. Since $Q$ lies inside the polygon, the corners $g_0,\dots,g_{n-1}$ go once around $Q$, counterclockwise. So the vectors $h_0,\dots,h_{n-1}$ go once around the origin, clockwise. We choose their angles such that $\theta_0>\theta_1>\dots>\theta_{n-1}>\theta_0-2\pi$. Because $\det(h_1,h_4)=-f_{14}(Q)>0$, we have $\theta_1-\theta_4>\pi$.

We look for matrices $C$ and $D$ with $C_i-D_i=(-1)^ih_i$. For $i=0,3,4$ let $C_i=(-1)^ih_i$ and $D_i=0$. For $j=1,2,5$ let $C_j=0$ and $D_j=-(-1)^jh_j$. The columns $C_0,C_3,C_4$ have the angles $\theta_0,\ \theta_3+\pi,\ \theta_4+2\pi$, and $D_1,D_2,D_5$ have the angles $\theta_1,\ \theta_2+\pi,\ \theta_5+2\pi$. Because $Q$ lies in the triangles $034$ and $125$, each of these triples increases, by less than $\pi$ altogether. For the labels in $T$ we choose angles in the interval from $\theta_4+2\pi$ to $\theta_1+\pi$, which is not empty, in the order
\begin{equation}\label{eq:chain}
\theta_4+2\pi<\gamma_6<\delta_6<\delta_7<\gamma_7<\gamma_8<\delta_8<\delta_9<\gamma_9<\dots<\theta_1+\pi.
\end{equation}
So $\gamma_j<\delta_j$ for even $j$, and $\delta_j<\gamma_j$ for odd $j$. Let $C_j$ have the angle $\gamma_j$ and $D_j$ the angle $\delta_j$. Then the angles of the nonzero columns of $C$ increase from $\theta_0$ to less than $\theta_0+\pi$, and those of $D$ increase from $\theta_1$ to less than $\theta_1+\pi$. So $C\in S$ and $D\in S'$ for all choices of the lengths. It remains to choose the lengths of $C_j$ and $D_j$ for $j\in T$ such that $C_j-D_j=(-1)^jh_j$. The angle of $(-1)^jh_j$ is $\theta_j+2\pi$ for even $j$ and $\theta_j+3\pi$ for odd $j$. Both $\gamma_j$ and $\delta_j$ lie between these two numbers, because $\theta_j<\theta_4$ and $\theta_1<\theta_j+2\pi$. So the first case of the angle rule \eqref{eq:angle} applies if $j$ is even, and the second case if $j$ is odd. Hence such lengths exist, and $CZ=DZ$ is a common point.

\lead{Overlap for $\Delta>0$: from $k-1$ to $k$} Let $k\ge3$, and suppose that the claim holds for $k-1$ and the same $m$. Let $t=n-1$ be the last label. The vectors $g_0,\dots,g_{t-1}$ belong to a positive matrix for $k-1$ and $m$, with the same $\Delta>0$. So there are vectors $a_0,a_3,a_4$ and $b_j$ with $j\in J$, $j\ne t$, in $\R^m$ that satisfy \eqref{eq:ab} without the term for $t$, such that all $m\times m$ minors of the lists \eqref{eq:lists} without $b_t$ are positive. We need one more vector $b_t$.

Let $v_0,v_1,\dots,v_{m-1}$ be the last $m$ vectors of the first list, beginning with the last one, and let
\[
\beta=v_0-\eta v_1+\eta^2v_2-\dots+(-\eta)^{m-1}v_{m-1}
\]
with a small $\eta>0$. Then $\det(x_1,\dots,x_{m-1},\beta)>0$ for all vectors $x_1,\dots,x_{m-1}$ that follow each other in this order in one of the two lists. Indeed, let $r$ be the smallest number such that $v_r$ is not among them. The terms before $(-\eta)^rv_r$ contribute nothing. The vectors $v_{r-1},\dots,v_0$ are the last ones among the $x_i$, and moving $v_r$ to its place before them gives the sign $(-1)^r$. So the term with $v_r$ contributes $\eta^r$ times a positive minor. The two lists have the vectors $b_6,\dots,b_{t-1}$ in common, and there are $k+m-4\ge m-1$ of them. So $v_0,\dots,v_{m-2}$ belong to both lists. If $v_{m-1}$ does not belong to the second list, then it is $a_4$, and it is needed there only if $x_1,\dots,x_{m-1}$ are all of $b_6,\dots,b_{t-1}$. The argument is the same in this case, since $\det(a_4,b_6,\dots,b_{t-1})>0$ is a minor of the first list.

Write $g_t=\kappa_0g_0+\kappa_1g_1+\kappa_2g_2$. For a small $\varepsilon>0$ put
\[
b_t=\varepsilon\beta,\qquad a_0'=a_0+\varepsilon\kappa_0\beta,\qquad b_1'=b_1-\varepsilon\kappa_1\beta,\qquad b_2'=b_2-\varepsilon\kappa_2\beta,
\]
and leave the other vectors as they are. Then \eqref{eq:ab} holds with the term for $t$. If $\varepsilon$ is small, the minors without $b_t$ are still positive, and those with $b_t$ are $\varepsilon$ times numbers close to the positive determinants above. So all minors of the two lists are positive, and by Lemma~\ref{lem:lists} there is a common point for $k$.

\lead{Both signs occur} Let the rows of $Z$ be $(1,x_i,\dots,x_i^{k+m-1})$ with $x_0<x_1<\dots<x_{n-1}$. By the formula for Vandermonde determinants
\[
[abc]=q\,\omega_a\omega_b\omega_c\,V(a,b,c),\qquad V(a,b,c)=(x_b-x_a)(x_c-x_a)(x_c-x_b),
\]
with positive numbers $q,\omega_0,\dots,\omega_{n-1}$. Each of the labels $0,\dots,5$ occurs once in $[025][134]$ and once in $[014][235]$. So $\Delta(Z)$ has the sign of $V(0,2,5)V(1,3,4)-V(0,1,4)V(2,3,5)$. For $x_0,\dots,x_5=0,1,2,3,\theta,5$ this is $60(\theta-1)(\theta-3)-6\theta(\theta-1)=18(\theta-1)(3\theta-10)$. This has both signs for $3<\theta<5$. The proof of Theorem~\ref{thm:pair} is complete.\hfill$\square$

\section{Cells with two opposite pairs}\label{sec:fold}

From here to the end of Section~\ref{sec:sphere} we have $k=2$, $m=4$ and $n=8$. So $\ell=2$, and the vectors $g_0,\dots,g_7$ lie in the plane. For vectors in the plane we write $[x,y]=\det(x,y)$. Thus $[g_i,g_j]>0$ for $i<j$.

\lead{Rotations} If $Z_0,\dots,Z_7$ are the rows of a positive matrix, then so are $Z_1,\dots,Z_7,-Z_0$. If $C_0,\dots,C_7$ are the columns of a nonnegative matrix, then so are $C_1,\dots,C_7,-C_0$. The product $CZ$ does not change. So we may rotate the labels.

\lead{The cells} We prove Theorem~\ref{thm:fold}. By a rotation we may assume that the two opposite pairs are among $01,23,45,67$. Then this is true for all blocks with two labels. Let $h=01|23|45|67$ be the four-mass cell. For a set $R$ of indices let $P_R$ be the cell that we get from $h$ if we split the pairs $\{2j,2j+1\}$ with $j\in R$ into single labels. The cells in the theorem are the $P_R$ with $R\subset\{0,2\}$ or $R\subset\{1,3\}$. We have $P_\emptyset=h$ and $P_{\{0\}}=0|1|23|45|67$.

\lead{A point of the four-mass cell} Let $w_j=g_{2j}+g_{2j+1}$ for $j=0,\dots,3$. Then $[w_i,w_j]>0$ for $i<j$. For positive numbers $a_0,\dots,a_3$ let $C$ be the matrix with the columns
\[
C_{2j}=C_{2j+1}=a_jw_j .
\]
It belongs to $h$. Let $Y^*$ be the row space of $CZ$. By \eqref{eq:diff} the matrices $D$ with $DZ=CZ$ have the columns $D_i=C_i-(-1)^iAg_i$ with a $2\times2$ matrix $A$. For a matrix $A$ let $L_A$ be the quadratic form $L_A(w)=[w,Aw]$. An easy computation gives
\begin{equation}\label{eq:q}
q_j(D):=\frac{[D_{2j},D_{2j+1}]}{a_j}=L_A(w_j)-d_j\det A,\qquad d_j=\frac{[g_{2j},g_{2j+1}]}{a_j}.
\end{equation}
We have $L_A=0$ if and only if $A$ is a multiple of the identity. Every quadratic form in two variables is $L_A$ for some $A$, and it is determined by its values at three of the vectors $w_j$. So up to a factor there is one relation $\sum_j\lambda_jL(w_j)=0$ that holds for all quadratic forms $L$. Its coefficients alternate in sign. To see this, insert the form $L(w)=[w_i,w]\,[w_{i+1},w]$ for $i=0,1,2$. It vanishes at $w_i$ and $w_{i+1}$ and is positive at the other two vectors. Now \eqref{eq:q} gives
\begin{equation}\label{eq:mu}
\sum_j\lambda_j\,q_j(D)=-\mu\det A,\qquad\mu=\sum_j\lambda_jd_j.
\end{equation}

\lead{The choice of the point} Let $R\subset\{0,2\}$ or $R\subset\{1,3\}$ be nonempty. We choose the sign of the relation such that $\lambda_j>0$ for $j\in R$. Let $H$ be a positive definite quadratic form and let $\varepsilon\ne0$ be a small number. Since we can choose the $a_j$, we can prescribe the $d_j$. We take $d_j=H(w_j)+\varepsilon$ for $j\in R$ and $d_j=H(w_j)$ for $j\notin R$. Then $\mu=\varepsilon\sum_{j\in R}\lambda_j$ has the sign of $\varepsilon$.

\begin{lemma}\label{lem:lift}
If $\varepsilon$ is close enough to $0$, then $C$ is the only lift of $Y^*$ in the closure of $h$. If moreover $\varepsilon>0$, then $C$ is also the only lift of $Y^*$ in the closure of $P_R$.
\end{lemma}

\begin{proof}
Let $D$ be another lift in one of the two closures, written as above. By Lemma~\ref{lem:orient} its minors are not negative. So $q_j(D)=0$ for $j\notin R$, and $q_j(D)\ge0$ for $j\in R$, with equality for the closure of $h$. If $\det A=0$, then \eqref{eq:mu} shows that all $q_j(D)$ vanish, because $\lambda_j>0$ for $j\in R$. Then $L_A$ vanishes at all $w_j$ by \eqref{eq:q}. So $A$ is a multiple of the identity with determinant $0$. Hence $A=0$ and $D=C$.

Let $\det A\ne0$. For the closure of $h$ the left side of \eqref{eq:mu} is $0$ and the right side is not, a contradiction. For the closure of $P_R$ and $\varepsilon>0$ we get $\det A<0$. Let $B=A/\det A$. By \eqref{eq:q} the numbers $d_j-L_B(w_j)=q_j(D)/|\det A|$ are not negative, and they vanish for $j\notin R$. Moreover $\sum_j\lambda_j(d_j-L_B(w_j))=\mu$. So $0\le d_j-L_B(w_j)\le\mu/\lambda_j$ for $j\in R$. Hence $L_B(w_j)-H(w_j)$ is at most a constant times $\varepsilon$ for all $j$, and $L_B$ is positive definite if $\varepsilon$ is small. But $\det B<0$. So $B$ has a real eigenvector $x$, and $L_B(x)=[x,Bx]=0$, a contradiction.
\end{proof}

\lead{The fold} We choose a matrix $M(Y)$ with row space $Y$ that depends smoothly on $Y$ near $Y^*$, with $M(Y^*)=CZ$. Each plane near $C$ has an image $Y$ near $Y^*$ and exactly one matrix $D$ with $DZ=M(Y)$. So $q_0,\dots,q_3$ are smooth functions of the planes near $C$. If we change the columns of $C$ by small vectors $\dot C_i$, then to first order $q_j$ changes by
\begin{equation}\label{eq:dq}
dq_j=[w_j,\dot C_{2j+1}-\dot C_{2j}].
\end{equation}
We do not have to normalize the new matrix, since $q_j=0$ at $C$. In particular the four differentials are linearly independent.

Fix an index $s\in R$, and let $q'$ stand for the three numbers $q_j$ with $j\ne s$. Let $t$ be a smooth function near $C$ that is half the trace of $A$ over $Y^*$. If $L_A(w_j)=0$ for all $j\ne s$ and the trace of $A$ is $0$, then $A=0$. So $(Y,t,q')$ are coordinates near $C$, and there is a smooth function $F$ with
\[
q_s=F(Y,t,q').
\]
Over $Y^*$ we know this function by \eqref{eq:mu}. If $q'=0$, then \eqref{eq:q} shows that $A$ differs from $t$ times the identity by $O(\det A)$, and so $\det A=t^2+O(t^4)$. Hence
\begin{equation}\label{eq:F}
F(Y^*,t,0)=-\frac{\mu}{\lambda_s}\bigl(t^2+O(t^4)\bigr),\qquad\frac{\partial F}{\partial q_j}(Y^*,0,0)=-\frac{\lambda_j}{\lambda_s}\quad(j\ne s).
\end{equation}
Thus for all $Y$ near $Y^*$ the function $t\mapsto F(Y,t,0)$ has exactly one critical point near $0$. It is a maximum if $\mu>0$ and a minimum if $\mu<0$. Let $\phi(Y)$ be the value there. At $Y^*$ we have $\phi=0$, and the differential of $\phi$ is the part of $dF$ that belongs to $Y$. Now \eqref{eq:F} gives
\begin{equation}\label{eq:dphi}
d\phi=\frac1{\lambda_s}\sum_{j=0}^3\lambda_j\,dq_j\qquad\text{at }C.
\end{equation}
So $d\phi\ne0$, and near $Y^*$ the set $\phi=0$ is a smooth hypersurface. The image of $h$ is folded along it.

\begin{lemma}\label{lem:sides}
Let $\varepsilon$ be as in Lemma~\ref{lem:lift}. In a neighborhood of $Y^*$ the following holds.
\begin{enumerate}
\item The closed image of $h$ is $\{\mu\phi\ge0\}$, and all points with $\mu\phi>0$ belong to the image of $h$.
\item If $\mu>0$, then the closed image of $P_R$ is $\{\phi\ge0\}$, and all points with $\phi>0$ belong to the image of $P_R$. But the amplituhedron contains all points of the neighborhood.
\item If $\mu<0$, then the closed image of $P_R$ contains all points of the neighborhood.
\end{enumerate}
\end{lemma}

\begin{proof}
Near $C$ all minors except the four numbers $q_j$ are positive. The closures are compact. So by Lemma~\ref{lem:lift} all lifts of planes near $Y^*$ in the closure of $h$ are near $C$, and for $\mu>0$ this also holds for $P_R$.

(i) A plane $Y$ has a lift in $h$ near $C$ if and only if $F(Y,t,0)=0$ for a small $t$. For $\mu>0$ the maximum $\phi(Y)$ must be $\ge0$, and for $\mu<0$ the minimum $\phi(Y)$ must be $\le0$.

(ii) A plane $Y$ has a lift near $C$ in the closure of $P_R$ if and only if $F(Y,t,q')\ge0$ for a small $t$ and small $q_j$ with $q_j\ge0$ for $j\in R$ and $q_j=0$ for $j\notin R$. By \eqref{eq:F} the function $F$ decreases if such a $q_j$ increases. So this is possible if and only if $\phi(Y)\ge0$. If $\phi(Y)>0$, we can choose all $q_j$ with $j\in R$ positive. For the last claim take an index $i$ with $\lambda_i<0$. By \eqref{eq:F} the function $F$ increases with $q_i$. So if $q_i$ is a fixed small positive number and the other two entries of $q'$ are positive and much smaller, then $F(Y,0,q')>0$ for all $Y$ near $Y^*$. Hence these $Y$ have lifts for which all minors are positive.

(iii) For a fixed small $t\ne0$ we have $F(Y^*,t,0)>0$, and so $F(Y,t,0)>0$ for all $Y$ near $Y^*$.
\end{proof}

\begin{lemma}\label{lem:contact}
Let $S$ be a cell whose image contains no points with $\mu\phi>0$ near $Y^*$. Then $Y^*$ does not belong to the closed image of $S$.
\end{lemma}

\begin{proof}
Suppose that $Y^*$ has a lift $D$ in the closure of $S$. As before let $DZ=CZ$ and $D_i=C_i-(-1)^iAg_i$. If we multiply the column $D_i$ by $1+\tau$ with a small $\tau$, positive or negative, the matrix stays in the closure of $S$. So along this path $\mu\phi\le0$, with equality for $\tau=0$, and the derivative of $\phi$ at $\tau=0$ is zero. We obtain the same product with $Z$ if we add $\tau D_i$ to the column $C_i$ of $C$. So by \eqref{eq:dphi} and \eqref{eq:dq} we have $[w_j,D_i]=0$ for $i=2j$ and $i=2j+1$. Hence $A$ maps both $g_{2j}$ and $g_{2j+1}$ to multiples of $w_j$. These two vectors are a basis of the plane. So for each $j$ the image of $A$ consists of multiples of $w_j$. This implies $A=0$ and $D=C$. Thus the closure of $S$ contains a point of $h$, and $h\le S$. By Lemma~\ref{lem:sides}(i) the closed image of $S$ then contains all points near $Y^*$ with $\mu\phi>0$. But by assumption it contains none of them.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fold}]
Suppose that $P_R$ belongs to a subdivision of the amplituhedron. If $R$ is empty, we use the lemmas for $R=\{0\}$. Let $\varepsilon>0$. Near $Y^*$ the closed image of $P_R$ is $\{\phi\ge0\}$, and its image contains all points with $\phi>0$. The images of the other cells of the subdivision are disjoint from it. So by Lemma~\ref{lem:contact} their closed images do not contain $Y^*$. But the closed images of all cells of the subdivision fill the amplituhedron. So near $Y^*$ the amplituhedron is $\{\phi\ge0\}$, which contradicts Lemma~\ref{lem:sides}(ii).

Now suppose that the closed image of $P=P_{\{0\}}$ has a proper subdivision. The cell $P$ itself does not belong to it, since the image of $P$ is dense in the closed image. Take $R=\{0\}$, and first let $\varepsilon>0$. The point $Y^*$ lies in the closed image of a cell $S$ of the subdivision. By Lemma~\ref{lem:lift} the closure of $S$ contains $C$. So $h\le S\le P$. Because $\dim P=\dim h+1$ and $S\ne P$, we have $S=h$. Hence $h$ belongs to the subdivision. Now let $\varepsilon<0$. This gives another point $Y^*$. By Lemma~\ref{lem:contact} the closed images of the cells other than $h$ do not contain it. So near $Y^*$ the closed image of $P$ is $\{\phi\le0\}$, which contradicts Lemma~\ref{lem:sides}(iii).
\end{proof}

The proof works in the same way for $k=2$, every even $m\ge4$ and $n=m+4$, if the cells have the labels $8,\dots,n-1$ as further single labels.

\section{All subdivisions with eight labels}\label{sec:list}

We prove Theorem~\ref{thm:list}, still for $k=2$, $m=4$, $n=8$. The plan is as follows. First we list the cells that can occur in a subdivision. Then we look at small pieces of the boundary, the \emph{flags}, and show that every tiling contains each flag in exactly one tile. This leaves only finitely many possibilities, which a program can list. Finally we show that all of them are tilings, for all positive matrices.

\lead{Which cells can occur} Let $S$ be a cell with $w$ nonzero columns and $b$ blocks, where the largest block has $s$ labels. If its image has dimension $8$, then
\begin{equation}\label{eq:bounds}
w+b-4\ge8\qquad\text{and}\qquad w-s\ge5.
\end{equation}
The first number is $\dim S$. For the second bound take a nonzero vector in the plane $C\in S$ that vanishes on the largest block. So $CZ$ contains a nonzero combination of only $w-s$ rows of $Z$. If $w-s\le4$, this is not true for a general plane in $\R^6$. The image of the top cell $0|1|2|3|4|5|6|7$ is dense, so no other cell can occur together with it. By Theorem~\ref{thm:fold} the $14$ cells with two opposite pairs do not occur. There remain $176$, $96$, $32$ and $8$ cells of dimension $8$, $9$, $10$ and $11$.

\lead{Five labels outside a block} Let $S$ be a cell with a block $E$ and exactly five other labels with nonzero columns. By a rotation we may assume that these labels $k_0<k_1<\dots<k_4$ come before those in $E$. Every plane $C\in S$ contains a vector that vanishes on $E$ and has positive entries $c_0,\dots,c_4$ at $k_0,\dots,k_4$. Let $u=\sum_ic_iZ_{k_i}$. We subtract a multiple of this vector from a second vector of $C$, such that the entry at $k_0$ becomes $0$. This second vector gives
\begin{equation}\label{eq:second}
v=\sum_jt_jB_j+\sum_{e\in E}y_eZ_e,\qquad B_j=\sum_{i\ge j}c_iZ_{k_i}.
\end{equation}
Here $j$ runs through those numbers $1,\dots,4$ for which $k_{j-1}$ and $k_j$ are in different blocks, and the numbers $t_j$ and $y_e$ are positive. All positive values occur. The plane $Y$ spanned by $u$ and $v$ meets the span of $Z_{k_0},\dots,Z_{k_4}$ only in the multiples of $u$, because the determinants $\det(Z_{k_0},\dots,Z_{k_4},Z_e)$ are positive. So $Y$ determines $u$ and the numbers $c_i$ up to a common factor.

Take the vectors $B_j$ and $Z_e$ in \eqref{eq:second} in this order, and consider them in the five-dimensional quotient of $\R^6$ by $u$. Any five of them have a positive determinant. Indeed, if we subtract from $u$ and from each chosen $B_j$ the next chosen one, we get positive combinations of the $Z_{k_i}$ over successive groups of labels, and the determinant is a sum of positive multiples of minors of $Z$. As in the proof of Lemma~\ref{lem:orient} there is a linear function that is positive on all these vectors. So we can scale them such that they are the corners of a \emph{cyclic polytope} of dimension $4$. For a given $u$ the planes $Y$ correspond to the interior points of this polytope.

The number of corners is $\dim S-3$. So we find the following.
\begin{itemize}
\item The image of $S$ is open, because $u$ depends continuously on $Y$, and $v$ can be any interior point.
\item If $\dim S=8$, the polytope is a simplex, and $S$ is a tile. All $176$ cells of dimension $8$ in our list are of this kind.
\item If $\dim S=9$, the polytope has six corners. Such a polytope has exactly two tilings by simplices on its corners. One consists of the three simplices that miss the first, third or fifth corner, the other one of those that miss the second, fourth or sixth corner. If we leave out a corner $B_j$, then two blocks are joined. If we leave out $Z_e$, then the column $e$ becomes zero. So the closed image of $S$ has two tilings with three tiles each. If a tiling of the amplituhedron contains one of these triples, we can exchange it for the other one. There are $88$ cells of this kind.
\end{itemize}

\lead{The other cells} The cells in our list that have no such block have seven single labels, or they have eight labels and one, two or three pairs. Their images are open, too. For seven single labels the cell is open in the space of all planes on these labels. The rows of $Z$ at these labels give a surjective linear map from $\R^7$ to $\R^6$, and so $C\mapsto CZ$ maps open sets of such planes to open sets. Now let there be pairs $\{i,i+1\}$ with columns $p_i$ and $r_ip_i$. By a rotation we may assume that $\{7,0\}$ is not among them. If we change $C$ by the columns $(-1)^jAg_j$, then the image does not change. To first order the minor of the pair changes, up to a sign, by
\[
[\,p_i,\;A(g_{i+1}+r_ig_i)\,].
\]
These are at most three linear functions of $A$. They are linearly independent, because no two of the vectors $p_i$ are parallel and no two of the vectors $g_{i+1}+r_ig_i$ are parallel. Near our plane the cell is given by the vanishing of these minors. So to first order every change of the plane is the sum of a change within the cell and one that does not change the image. Hence the derivative of $C\mapsto CZ$ on the cell is surjective, and the image of the cell is open.

\lead{Flags} Let $a$ be a label and let $c=a+2$, $a+3$ or $a+4$, modulo $8$. We rotate the labels such that $a<a+1<c<c+1$ come first among the labels $a,a+1,\dots,a+7$, and let $E$ consist of the labels after $c+1$. It has $4$, $3$ or $2$ elements. On the amplituhedron we consider the function
\[
\delta(Y)=\det(CZ,Z_a,Z_{a+1},Z_c,Z_{c+1})=\sum_{i<j}p_{ij}(C)\,\det(Z_i,Z_j,Z_a,Z_{a+1},Z_c,Z_{c+1}),
\]
where $C$ is a lift of $Y$ and $i,j$ are different from $a,a+1,c,c+1$. By Lemma~\ref{lem:orient} the plane $Y$ determines this number up to a positive factor, which depends on the choice of $C$. We only use the sign of $\delta$ and, where $\delta=0$, the sign of its derivative. The factor changes neither of them. No term is negative. So $\delta(Y)=0$ if and only if the columns of $C$ outside of $a,a+1,c,c+1$ are parallel.

Now fix a vector $u=c_0Z_a+c_1Z_{a+1}+c_2Z_c+c_3Z_{c+1}$ with positive $c_0,\dots,c_3$. Let $Q$ be the set of the planes that are spanned by $u$ and a vector $v=t_1B_1+t_2B_2+t_3B_3+\sum_{e\in E}y_eZ_e$ with nonnegative coefficients. Here $B_1,B_2,B_3$ are the partial sums of $u$ that begin with $c_1$, $c_2$ and $c_3$. As before $Q$ is a cyclic polytope of dimension $4$ with the corners $B_1,B_2,B_3$ and $Z_e$, $e\in E$. It has $7$, $6$ or $5$ corners. The facets of a cyclic polytope of dimension $4$ are simplices. They belong to the pairs of disjoint sides of a polygon with the same number of corners, and so there are $14$, $9$ or $5$ facets. A \emph{flag} consists of $a$, $c$ and one of these facets. There are $8\,(14+9+5)=224$ flags.

Let $Y\in Q$, and suppose that one of the numbers $y_e$ is positive. We determine all lifts $C$ of $Y$. We have $\delta(Y)=0$, so the columns of $C$ outside of $a,a+1,c,c+1$ are parallel, and $C$ contains a vector that vanishes there. Since $Y$ meets the span of $Z_a,Z_{a+1},Z_c,Z_{c+1}$ only in the multiples of $u$, this vector has the entries $c_0,\dots,c_3$, up to a factor. Now the signs of the minors show that the columns between $a+1$ and $c$ are zero. So $C$ belongs to a cell $T'$ in which $a,a+1,c,c+1$ have nonzero columns and the other nonzero columns form one block in $E$. The number of corners of $Q$ that belong to $T'$ is $\dim T'-2$. If it is five, then in $Q$ the image of $T'$ is the interior of a simplex. We say that a tile $T$ \emph{contains} a flag if there is such a cell $T'\le T$ with five corners whose simplex has the given facet.

\begin{lemma}\label{lem:flags}
In a tiling every flag is contained in exactly one tile, and for only one cell $T'$.
\end{lemma}

\begin{proof}
Fix $a$, $c$ and $u$. The closed images of the tiles cover $Q$. For a general plane in $Q$ the lifts in the closure of a tile $T$ belong to cells $T'\le T$ as above. Such a cell cannot have six corners, because then $T'=T$, but $\delta$ does not vanish on the open image of $T$. Cells with fewer than five corners only give sets of smaller dimension. So the closed simplices of the tiles cover $Q$.

We show that these simplices do not overlap. Let $T'\le T$ be a cell with five corners. The cell $T$ arises from $T'$ if we add a column to a block or split a block into two. In both cases there is one additional positive parameter. Since $\delta$ does not vanish on $T$, one of the minors in the sum for $\delta$ becomes positive, and this happens to first order in the parameter. Within $T'$ the plane $Y$ determines $u$ and the five coefficients. So near the image of $T'$ the image of $T$ contains all planes with $\delta>0$. If two simplices, from the same tile or from different tiles, had a common interior point, then the planes nearby with $\delta>0$ would have two different lifts in tiles of the tiling. This is impossible.

Let $G$ be a facet of $Q$. The corners of $G$ are the only corners of $Q$ in its hyperplane. So near a general point of $G$ the simplices that cover $Q$ have the facet $G$. There is only one of them, since two would overlap.
\end{proof}

\lead{The tilings} For each of the $176$ tiles the program computes the flags that it contains. Every tile contains at least one flag and none of them twice. By Lemma~\ref{lem:flags} a tiling is a set of tiles that contains each of the $224$ flags exactly once. A complete search gives $3262$ such sets, each with $20$ tiles.

They are all tilings. By a theorem of Even-Zohar, Lakrec and Tessler \cite[Theorems~1.3--1.6]{ELT} the $20$ cells that belong to the chord diagrams with two chords on eight markers form a tiling for every positive $Z$. We begin with this tiling and exchange triples of tiles as above in all possible ways, for the $88$ cells with six corners. In this way we reach $1631$ of the sets. The rotation of the first tiling by one label is a tiling, too. From there we reach the other $1631$ sets. So there are exactly $3262$ tilings, the same for all positive matrices $Z$.

\lead{Tilings of the larger cells} Let $P$ be one of the $136$ cells of dimension $9$, $10$ or $11$. We look for a tiling of the amplituhedron in which every tile either lies in the closure of $P$ or has an image disjoint from that of $P$. Then the tiles in the closure of $P$ are a tiling of the closed image of $P$, because the image of $P$ is open. For the $88$ cells with six corners we already know such tilings. Up to rotation there are six other cells:
\[
\begin{array}{@{}l@{\quad}l@{\quad}l@{}}
0|12|3|45|67\ (5,15),&0|1|2|3|4|567\ (6,14),&0|1|2|3|4|5|6\ (6,14),\\
0|1|2|3|45|67\ (9,11),&0|1|2|34|5|67\ (9,11),&0|1|2|3|4|5|67\ (14,6).
\end{array}
\]
For each of them the program finds a tiling as desired. The numbers in brackets count the tiles inside and outside. For the $71$ tiles outside we have to know that the images are disjoint. By Proposition~\ref{prop:few} this does not depend on $Z$. By the proof of the proposition the vectors $(-1)^iAg_i$ can have only finitely many patterns of directions, up to homeomorphisms of the circle: the angles are $i\pi\pm i\pi/8$, or the vectors are all parallel. For each pattern the angle rule gives finitely many systems of inequalities between the angles of the blocks of the two cells. The program shows that none of them has a solution.

\lead{All subdivisions} We say that $P$ contains the flags that are contained in the tiles of its tiling. No flag occurs twice there, and the program checks that these are the flags of all tiles in the closure of $P$. Now \emph{a set of the $312$ cells is a proper subdivision of the amplituhedron if and only if every flag is contained in exactly one cell of the set.} To see this, we replace each cell of the set by its tiling. All images are open. So if the set is a subdivision, we get a tiling of the amplituhedron, and Lemma~\ref{lem:flags} applies. Conversely, if every flag is contained in exactly one cell, then the new set contains every flag exactly once. So it is one of the $3262$ tilings, and no tile occurs twice. If the images of two cells of the original set had a common point, they would have a common open set, and two different tiles would overlap. The union of the images is dense, since this is true for the tiling.

So every subdivision can be refined to a tiling. A complete search gives $39634$ proper subdivisions. In the same way we find the proper subdivisions of the closed image of a cell $P$: they are the sets of other cells in the closure of $P$ that contain each flag of $P$ exactly once. Table~\ref{tab:cells} has the numbers.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}clccc@{}}
\toprule
dimension&cells&how many&proper subdivisions&tilings\\
\midrule
$8$&tiles&$176$&$0$&$1$\\
$9$&seven labels, one pair&$56$&$2$&$2$\\
$9$&eight labels, one block of three and one pair&$32$&$2$&$2$\\
$9$&three pairs, like $01|23|4|56|7$&$8$&$2$&$2$\\
$10$&seven single labels&$8$&$14$&$7$\\
$10$&eight labels, one block of three&$8$&$14$&$7$\\
$10$&two pairs, like $01|23|4|5|6|7$&$8$&$23$&$10$\\
$10$&two pairs, like $01|2|34|5|6|7$&$8$&$36$&$14$\\
$11$&one pair&$8$&$793$&$146$\\
\bottomrule
\end{tabular}
\caption{The $312$ cells that occur in proper subdivisions, and how their closed images can be subdivided.}\label{tab:cells}
\end{table}

\lead{Flips} By the table the closed image of each of the $96$ cells of dimension $9$ has exactly two proper subdivisions, and both are tilings. The program shows that they have the same number of tiles and no tile in common, and that together they contain all tiles in the closure of the cell. This is what Galashin and Lam conjectured in general \cite[Conjecture~13.10]{GL}. (For $k=3$, $m=4$ and $n=11$ there is a cell with two tilings that have six and seven tiles \cite{ALY}.) To exchange one of the two tilings for the other inside a tiling of the amplituhedron is called a \emph{flip}. There are $10816$ flips between the $3262$ tilings, and the program checks that they connect all of them. The proof of Theorem~\ref{thm:list} is complete.\hfill$\square$

\section{Two caps and a ring}\label{sec:sphere}

We prove Theorem~\ref{thm:sphere}. Let $\Omega$ be the partially ordered set of the proper subdivisions. The proof takes $\Omega$ apart into three pieces, which are shown in Figure~\ref{fig:ring}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
\begin{scope}
\foreach \i in {0,...,7} {\coordinate (c\i) at (\i*45+112.5:1.5); \node[ink] at (\i*45+112.5:1.76) {\small$\i$};}
\draw[dim,line width=.7pt] (c0)--(c1)--(c2)--(c3)--(c4)--(c5)--(c6)--(c7)--cycle;
\foreach \a/\b in {0/1,2/3,5/6} {\draw[rust,line width=2.6pt,line cap=round] (c\a)--(c\b);}
\node[ink] at (0,0) {\small$01|23|4|56|7$};
\end{scope}
\begin{scope}[shift={(5.1,0)}]
\coordinate (o0) at (135:1.95); \coordinate (o2) at (225:1.95); \coordinate (o4) at (315:1.95); \coordinate (o6) at (45:1.95);
\coordinate (i5) at (180:.72); \coordinate (i7) at (270:.72); \coordinate (i1) at (0:.72); \coordinate (i3) at (90:.72);
\fill[rust,opacity=.16,even odd rule] (o0)--(o2)--(o4)--(o6)--cycle (i5)--(i7)--(i1)--(i3)--cycle;
\fill[rust,opacity=.5] (o0)--(o2)--(i5)--cycle;
\draw[ink,line width=.7pt] (o0)--(o2)--(o4)--(o6)--cycle (i5)--(i7)--(i1)--(i3)--cycle (o0)--(i5)--(o2)--(i7)--(o4)--(i1)--(o6)--(i3)--cycle;
\foreach \p in {o0,o2,o4,o6,i5,i7,i1,i3} {\fill[ink] (\p) circle (.045);}
\node[ink] at (135:2.25) {\small$01$}; \node[ink] at (225:2.25) {\small$23$}; \node[ink] at (315:2.25) {\small$45$}; \node[ink] at (45:2.25) {\small$67$};
\node[ink] at (180:.40) {\scriptsize$56$}; \node[ink] at (270:.47) {\scriptsize$70$}; \node[ink] at (0:.40) {\scriptsize$12$}; \node[ink] at (90:.47) {\scriptsize$34$};
\end{scope}
\begin{scope}[shift={(10.2,0)}]
\path[fill=wave,fill opacity=.22] (9.2:1.75) arc (9.2:170.8:1.75) arc (180:360:1.728 and .42) -- cycle;
\path[fill=ink,fill opacity=.2] (-9.2:1.75) arc (-9.2:-170.8:1.75) arc (180:360:1.728 and .42) -- cycle;
\path[fill=rust,fill opacity=.42] (170.8:1.75) arc (180:360:1.728 and .42) arc (9.2:-9.2:1.75) arc (360:180:1.728 and .42) arc (189.2:170.8:1.75) -- cycle;
\draw[dim,line width=.7pt] (0,0) circle (1.75);
\draw[rust,line width=.7pt] (170.8:1.75) arc (180:360:1.728 and .42) (-170.8:1.75) arc (180:360:1.728 and .42);
\node[ink] at (0,.85) {\small first class}; \node[ink] at (0,-1.25) {\small second class}; \node[ink] at (0,-.43) {\small mixed};
\end{scope}
\end{tikzpicture}
\caption{Left: a mixed cell, given by three sides of an octagon. Middle: the ring of the mixed cells. Its corners are the cells with one pair, its edges those with two pairs, and its triangles those with three pairs. The dark triangle is the cell on the left. The outer and the inner square are missing. They would be the four-mass cells $01|23|45|67$ and $12|34|56|70$. Right: the subdivisions that refine only to tilings in the first class form a cap, and so do those for the second class. The mixed subdivisions join the two caps.}\label{fig:ring}
\end{figure}

\lead{Tools} The \emph{space} of a finite partially ordered set $X$ is its order complex. We call $X$ contractible if its space can be contracted to a point. We use three facts.
\begin{enumerate}
\item Suppose that the elements below $x$ have a largest element or that the elements above $x$ have a smallest element. Then removing $x$ does not change the homotopy type \cite{Sto}. The same is true if the set of the elements below $x$ or the set of the elements above $x$ is contractible, because the link of $x$ is the join of these two sets. If we can remove elements of the first kind until one element is left, we say that $X$ can be \emph{dismantled}. Then $X$ is contractible.
\item Let $f\colon X\to X'$ preserve the order. If for every $y\in X'$ the set of all $x$ with $f(x)\le y$ is contractible, or if this holds for every $y$ with $f(x)\ge y$, then $f$ is a homotopy equivalence \cite[Proposition~1.6]{Qui}.
\item If we add two elements to $X$ that are not comparable and lie below all elements of $X$, then the space becomes the suspension of the space of $X$.
\end{enumerate}

\begin{lemma}\label{lem:glue}
Let the finite partially ordered set $X$ be the disjoint union of $L_1$, $L_2$ and $M$. Suppose that everything below an element of $L_i$ is in $L_i$, for $i=1,2$. Suppose that $L_1$ and $L_2$ are contractible, and that for each $x\in M$ and $i=1,2$ the set of the elements of $L_i$ below $x$ is contractible. Then the space of $X$ is homotopy equivalent to the suspension of the space of $M$.
\end{lemma}

\begin{proof}
By (ii) the inclusion of $L_i$ into $L_i\cup M$ is a homotopy equivalence. So $L_i\cup M$ is contractible. Let $X'$ consist of $M$ and two elements $N_1$ and $N_2$ below $M$ as in (iii). Let $f\colon X\to X'$ be the identity on $M$ and map $L_i$ to $N_i$. This map preserves the order. The elements $x$ with $f(x)\ge N_i$ form the set $L_i\cup M$. For $y\in M$ the elements with $f(x)\ge y$ have the smallest element $y$. So $f$ is a homotopy equivalence by (ii).
\end{proof}

\lead{Mixed cells} We call a cell \emph{mixed} if it has all eight labels, if its blocks have at most two labels, if there is at least one pair, and if there are no two opposite pairs. Such a cell is given by the set of its pairs. We think of the pairs as sides of an octagon with the corners $0,\dots,7$. So the mixed cells correspond to the nonempty sets of sides in which no two sides are neighbors or opposite. A cell $P$ is in the closure of $P'$ if and only if the set of $P$ contains the set of $P'$.

These sets of sides form a complex with $8$ corners, $16$ edges and $8$ triangles. We write $i$ for the side $\{i,i+1\}$. The triangles are $\{i,i+2,i+5\}$ for $i=0,\dots,7$, modulo $8$. An edge $\{i,i+3\}$ belongs to two triangles, and an edge $\{i,i+2\}$ to only one. So the triangles form a closed ring, as in Figure~\ref{fig:ring}. Its boundary consists of two squares, $0,2,4,6$ and $1,3,5,7$. The order complex of the set of mixed cells is the barycentric subdivision of this ring. So it is homotopy equivalent to a circle.

\lead{Three pieces} In Section~\ref{sec:list} the tilings came in two classes with $1631$ elements each, and the exchanges for the $88$ cells with six corners do not lead from one class to the other. Let $L_1$ be the set of the subdivisions for which all tilings that refine them are in the first class. Let $L_2$ be the same for the second class, and let $M$ consist of the remaining, \emph{mixed} subdivisions. If a subdivision refines an element of $L_i$, then it is in $L_i$. The sets $L_1$, $L_2$ and $M$ have $19761$, $19761$ and $112$ elements. The program checks the following statements.
\begin{enumerate}
\item[(a)] Every mixed subdivision contains exactly one mixed cell. No other subdivision contains one.
\item[(b)] For every mixed cell $P$ the mixed subdivisions whose mixed cell is in the closure of $P$ can be dismantled.
\item[(c)] For every mixed subdivision the elements of $L_1$ that refine it can be dismantled, and so can those of $L_2$.
\end{enumerate}

\lead{The mixed subdivisions form a circle} We map a mixed subdivision to its mixed cell. Suppose that the mixed subdivision $\mathcal S$ refines $\mathcal S'$. Then the mixed cell $P$ of $\mathcal S$ is in the closure of a cell $P'$ of $\mathcal S'$. This cell has all eight labels, and its blocks have at most two labels, because they arise from those of $P$ by splitting. It is not the top cell, so it has a pair, and by Theorem~\ref{thm:fold} it has no opposite pairs. Hence $P'$ is the mixed cell of $\mathcal S'$, and our map preserves the order. By (b) and (ii) it is a homotopy equivalence. So the space of $M$ is homotopy equivalent to a circle.

\lead{The two caps} By symmetry it suffices to consider $L_1$, since the rotation by one label exchanges $L_1$ and $L_2$. The subdivisions in $L_1$ consist of tiles, of cells of dimension $9$ with six corners, and of cells of dimension $10$ with $14$ proper subdivisions. The proper subdivisions of the latter are the corners and the sides of a heptagon. A refinement of a subdivision consists of a subdivision of the closed image of each of its cells, and these can be chosen independently. So the elements below a subdivision in $L_1$, together with itself, are ordered like the faces of a product of segments and heptagons. This means that $L_1$ is the set of the faces of a complex of such polytopes. The corners of this complex are the $1631$ tilings of the first class.

The program contracts it in $1630$ steps. In each step it removes a tiling $\tau$ and all faces that contain it. In a product of segments and heptagons every face that contains a given corner is determined by its edges at this corner, and every set of these edges occurs. The program checks that different faces that contain $\tau$ also have different sets of edges at $\tau$. So these faces are ordered like the simplices of a complex $K_\tau$, whose corners are the edges at $\tau$. It also checks that $K_\tau$ can be reduced to one point in the following way: we leave out a corner $x$ if there is another corner that belongs to all maximal simplices that contain $x$. This does not change the homotopy type \cite{BM}. So $K_\tau$ is contractible, and by (i) we can remove $\tau$. Then we remove the faces that contained $\tau$, beginning with the largest ones. Below such a face there are now all its proper faces except $\tau$. Their space is a sphere without the open star of a corner. This is contractible, and so by (i) we can remove the face. In the end one tiling is left. So $L_1$ and $L_2$ are contractible.

\lead{The end of the proof} By (c) the assumptions of Lemma~\ref{lem:glue} are satisfied. So the space of $\Omega$ is homotopy equivalent to the suspension of a circle, and this is a sphere of dimension two. The proof of Theorem~\ref{thm:sphere} is complete.\hfill$\square$

\lead{Where a dimension is lost} Suppose that we admit sets of sides of the octagon with opposite sides, and only forbid neighbors. Then there are $14$ more sets, and they correspond to the $14$ cells in Theorem~\ref{thm:fold}. The two squares of the ring are now filled, each by a tetrahedron with its four corners. The ring with two filled ends is homotopy equivalent to a sphere of dimension two, and its suspension is a sphere of dimension three. This is the dimension that Galashin and Lam asked for. In this sense a dimension is lost because the four-mass cells and the cells around them cannot be used.

\section{What is left}\label{sec:left}

\lead{The list of tilings} Galashin and Lam also conjecture that the list of all tilings does not depend on $Z$ \cite[Conjecture~3.8(3)]{GL}. Theorem~\ref{thm:pair} does not contradict this. It would, if the two tiles belonged to a common tiling for some $Z$ with $\Delta(Z)<0$. We do not know whether this happens. For $k=m=2$ and $n=7$ or $8$ Parisi, Sherman-Bennett and Williams found the same tilings for all matrices that they tested \cite[Section~11.3]{PSW}.

\lead{Fewer labels} For $k=2$ the relation between two cells can change only for $n\ge m+5$. For $k\ge3$ we know this only for $n\le k+m+1$. The case $n=k+m+2$ is open.

\lead{Other shapes} We do not know the space of subdivisions for other values with $k\ge2$ and $n\ge k+m+2$, apart from the homology for $k=m=2$ and $n=6$ in \cite[Example~13.15]{GL}. By the remark at the end of Section~\ref{sec:fold} there are cells of dimension $2m$ that occur in no subdivision for $k=2$, every even $m\ge4$ and $n=m+4$. So the shape may be different there, too. It would be interesting to have a notion of subdivision that admits the four-mass cells and leads to a sphere of dimension $k(n-k-m)-1$.

\lead{Checks} Two programs come with this paper. The first one is an illustration of Theorem~\ref{thm:pair}. For nine pairs $(k,m)$ with $2\le k\le5$ and $2\le m\le4$ it builds a common point for five matrices with $\Delta>0$ and tests it directly, and for matrices with $\Delta<0$ it tests random points. It uses rational numbers. The second one is a part of the proofs in Sections~\ref{sec:list} and~\ref{sec:sphere}. It works with finite sets only and takes less than a minute. It also computes the Euler characteristic of the space in a separate way. Give a cell $P$ the weight $e(P)=1-\sum_{\mathcal S}\prod_{S\in\mathcal S}e(S)$, where $\mathcal S$ runs through the proper subdivisions of its closed image. Then the Euler characteristic is the sum of the products $\prod_{S\in\mathcal S}e(S)$ over all proper subdivisions $\mathcal S$ of the amplituhedron. The result is $19810-19808=2$. For a sphere of dimension three it would be $0$.

\section*{A note on process}
{\small\noindent
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program.

Sections~\ref{sec:list} and~\ref{sec:sphere} rest on finite computations, which one of the programs that come with the paper carries out. The other program is an illustration and not a part of the proof.

The decision to circulate this paper, and the judgment that the process behind it makes the results worth a referee's time, are the author's. The results are offered as proof candidates pending external review. No priority claim is made.\par}

\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize\color{dim}\textcopyright\ 2026 Adam Guetz. Text and figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The accompanying original code is licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.\end{minipage}

\begingroup\footnotesize
\begin{thebibliography}{99}
\setlength{\itemsep}{1.1pt}\setlength{\parsep}{0pt}
\bibitem{ALY} E. Akhmedova, T. Lam and C. Yost-Wolff, \emph{Two examples in amplituhedron tilings}. \arxiv{2611.05216}, version 2.
\bibitem{ABC} N. Arkani-Hamed, J. L. Bourjaily, F. Cachazo, A. B. Goncharov, A. Postnikov and J. Trnka, \emph{Scattering amplitudes and the positive Grassmannian}. \arxiv{1212.5605}.
\bibitem{AT} N. Arkani-Hamed and J. Trnka, \emph{The amplituhedron}. \arxiv{1312.2007}.
\bibitem{BM} J. A. Barmak and E. G. Minian, \emph{Strong homotopy types, nerves and collapses}. \arxiv{0907.2954}.
\bibitem{ELP} C. Even-Zohar, T. Lakrec, M. Parisi, M. Sherman-Bennett, R. Tessler and L. Williams, \emph{Cluster algebras and tilings for the $m=4$ amplituhedron}. \arxiv{2310.17727}.
\bibitem{ELT} C. Even-Zohar, T. Lakrec and R. J. Tessler, \emph{The amplituhedron BCFW triangulation}. \arxiv{2112.02703}.
\bibitem{GL} P. Galashin and T. Lam, \emph{Parity duality for the amplituhedron}. \arxiv{1805.00600}.
\bibitem{Gue} A. Guetz, \emph{Where does the four-mass cell split in two?} \href{https://doi.org/10.5281/zenodo.25622759}{doi:10.5281/zenodo.25622759}.
\bibitem{MMP} F. Mohammadi, L. Monin and M. Parisi, \emph{Triangulations and canonical forms of amplituhedra: a fiber-based approach beyond polytopes}. \arxiv{2010.07254}.
\bibitem{PSW} M. Parisi, M. Sherman-Bennett and L. K. Williams, \emph{The $m=2$ amplituhedron and the hypersimplex: signs, clusters, tilings, Eulerian numbers}. \arxiv{2104.08254}.
\bibitem{Pos} A. Postnikov, \emph{Total positivity, Grassmannians, and networks}. \arxiv{math/0609764}.
\bibitem{Qui} D. Quillen, \emph{Homotopy properties of the poset of nontrivial $p$-subgroups of a group}. Advances in Mathematics 28 (1978), 101--128.
\bibitem{RS} J. Rambau and F. Santos, \emph{The generalized Baues problem for cyclic polytopes I}. European Journal of Combinatorics 21 (2000), 65--83.
\bibitem{Sto} R. E. Stong, \emph{Finite topological spaces}. Transactions of the American Mathematical Society 123 (1966), 325--340.
\end{thebibliography}
\endgroup
\end{document}